\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols

\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=24mm]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{mathtools}
\usepackage{microtype}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={One-Step Vanishing in Towers of Automorphism Quotients},
  pdfauthor={Rui Hao},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{One-Step Vanishing in Towers of Automorphism Quotients}
\author{Rui Hao}
\date{December 16, 2026}

\begin{document}
\maketitle
\begin{abstract}
For the odd-primary lens-space tower, we quotient ordinary algebraic
\(K_1\) of Moore-generated local systems by the subgroup generated by
actual object automorphisms. For each prime \(p\ge 7\), restriction from
\(L^{17}(p)\) to \(L^9(p)\) is zero on these quotients, whereas the
quotient on \(L^9(p)\) contains an infinite-order class. The first
cutoff is therefore exactly level \(2\). More generally, we give an
explicit sufficient criterion for adjacent-layer vanishing at any target
level. The argument factors the original geometric restriction and
compares two actual triangles in the full Freyd group.
\end{abstract}
\noindent\textbf{MSC 2020:} 19D10 (primary); 55P42 (secondary).
\quad\textbf{Keywords:} algebraic $K$-theory; automorphism quotients; lens spaces; restriction maps.

\section{Introduction}\label{introduction}

For the tower of odd-primary lens spaces with its original indexing, the
first strict return to level \(1\) vanishes for every prime \(p\ge 7\),
while the identity return is nonzero. Thus \(c_p(1)=2\) in this range.
More generally, let \(m\ge 1\), let \(p\) be an odd prime, and write
\(d=8m\) and \(q=2(p-1)\). The sufficient condition for the exact first
cutoff at level \(m\) is \[
\boxed{\quad q(q-d-1)>d(m+2)\quad\Longrightarrow\quad c_p(m)=m+1.\quad}
\tag{P1}
\] Here \(c_p(m)\) denotes the first level \(n\ge m\) for which the
return to level \(m\) is zero. For example, \(2p\ge 9m+5\) implies (P1).
For \(m=1\), the smallest prime covered is \(7\): at \(p=7\) the
comparison is \(36>24\), and its left-hand side increases with \(p\).
The argument also shows that the first strict return already suffices
throughout the earlier range \(p\ge 24m+31\). No assertion is made about
the contribution of the remaining small primes to a maximum over all
primes.

For an arbitrary return span \(g=n-m\ge 1\), set \[
s=2+\lfloor m/g\rfloor,\qquad a=d(s-1),\qquad L=ds+2,\qquad
N=\left\lfloor\frac{ds+3}{q}\right\rfloor .
\tag{P2}
\] The corresponding sufficient condition is \[
\boxed{\quad ds<q(q-d-1)\quad\Longrightarrow\quad r^{(p)}_{m,m+g}=0.\quad}
\tag{P3}
\] Since \(d\) and \(q\) are multiples of four, the inequality in (P3)
is equivalent to \(N\le q-d-2\). It forces \(q\ge d+4\). The version
that does not preserve a splitting uses the stronger condition
\(ds<q(q-d-2)\). These are sufficient conditions for vanishing, not
converses. For example, at \(m=2\), \(p=11\), and \(g=1\), the
inequality in (P3) reads \(64<60\) and gives no conclusion about that
return.

The proof first factors the specified map of loop algebras. A
covering-space comparison then converts the original image into
differences of split rows in a bounded range. A filtered interpolation
over the coefficient ring makes those differences vanish in the complete
Freyd group. We use all ordinary \(K_1\) relations before passing to the
automorphism quotient. The final section distinguishes the hand proof
from its arithmetic verification.

\section{1. The restriction map, the ordinary denominator, and the
indexing}\label{the-restriction-map-the-ordinary-denominator-and-the-indexing}

Put \(R=\mathbb S_p^\wedge\), \(H=H\mathbb Z_p\), \(k=H\mathbb F_p\),
and \(\mathcal T=\operatorname{thick}_R(R/p)\). At an odd prime, let
\(G=C_p\), let \(\chi\) be its standard one-dimensional complex
character, and write \(Y_b=S(b\chi)/G\) for the quotient of the unit
sphere in \(b\chi\). The original indexing is \[
X_{j,p}=Y_{4j+1}=L^{8j+1}(p),\qquad X_{j,2}=\mathbb {RP}^{j},\qquad
\mathcal D(X)=\operatorname{Fun}(X,\mathcal T).
\] Set \(J_j^{(p)}=K_1(\mathcal D(X_{j,p}))/U\), where \(U\) is the
subgroup of ordinary algebraic \(K_1\) generated by the classes of all
automorphisms of objects of \(\mathcal D(X_{j,p})\). The map
\(r_{m,n}^{(p)}\) is restriction along the specified inclusion obtained
by adjoining zero coordinates. We use \(q\) for the integer \(2(p-1)\)
and \(\pi\) for a covering projection. The lens space
\(L^{2(p-1)j+1}(p)\) does not define the layer numbering here.

For reference, the earlier uniform estimate used \(h=4m+5\) and
\(t=2h\). Its integral comparison required \(6t-2\le 2p-4\), or
\(p\ge 24m+31\). The three-block construction required \(k_0\ge16h+24\)
and \(k_0\equiv1\pmod 4\), so \(k_0=16h+25\) was admissible. Then
\(4n+1\ge3k_0\) gave \(n\ge12h+19=48m+79\). For \(m=1\), the formal
prime threshold was \(55\), the least admissible prime was \(59\), and
the return was proved to vanish by level \(127\). Individual eventual
cutoffs were used for the finitely many smaller primes. The argument
below does not use this earlier estimate.

\subsection{The Freyd-group test on the original
quotient}\label{the-freyd-group-test-on-the-original-quotient}

For a small idempotent-complete stable category \(\mathcal E\), write
\(h_V=\operatorname{Hom}_{h\mathcal E}(-,V)\) and
\(G_{\rm F}(\mathcal E)=K_0(\operatorname{mod}(h\mathcal E))\), using
finitely presented contravariant additive functors and all short exact
sequence relations. The comparison input is the following exact sequence
for the additive-envelope localization: \[
0\longrightarrow J(\mathcal E)\xrightarrow{\theta}G_{\rm F}(\mathcal E)
\xrightarrow{\partial}K_0^{\rm split}(h\mathcal E).
\tag{P4}
\] Let \(\mathcal S=\operatorname{St}^{\rm add}\mathcal E\) be the
additive stable envelope and let \(\mathcal A\) be the kernel of the
canonical exact functor \(\mathcal S\to\mathcal E\). The
\href{https://arxiv.org/pdf/2502.03408\#page=12}{stable-envelope
construction} identifies the heart of the bounded \(t\)-structure on
\(\mathcal A\) with \(\operatorname{mod}(h\mathcal E)\): every arrow in
the stable category \(\mathcal E\) is an admissible epimorphism for this
purpose, and the corresponding cokernels in the heart are precisely the
finitely presented functors.
\href{https://arxiv.org/abs/2205.06104}{Localization} and the
\href{https://arxiv.org/abs/1212.5232}{theorem of the heart} give the
exact segment \[
K_1(\mathcal S)\longrightarrow K_1(\mathcal E)
 \longrightarrow G_{\rm F}(\mathcal E)
 \longrightarrow K_0(\mathcal S).
\] Take idempotent completions where needed. The kernel with its bounded
\(t\)-structure and the target \(\mathcal E\) are already idempotent
complete. To identify the first image, group finitely many additive
generators into a direct sum \(V\). The thick subcategory they generate
in \(\mathcal S\) is equivalent to the perfect modules over the
connective endomorphism ring spectrum
\(\tau_{\ge0}\operatorname{End}_{\mathcal E}(V)\). By the
\href{https://arxiv.org/abs/1001.2282}{connective-ring-spectrum
comparison in degrees zero and one}, its \(K_1\) is generated by
invertible matrices over \(\pi_0\operatorname{End}_{\mathcal E}(V)\),
which are automorphisms of the finite sums \(V^{\oplus r}\). Conversely,
every automorphism class lifts from the additive envelope. The finite
generating families are filtered and exhaust the envelope, so the first
image is precisely \(U\). The degree-zero comparison likewise gives
\(K_0(\mathcal S)=K_0^{\rm split}(h\mathcal E)\). Thus localization
embeds the quotient by the entire denominator. Its construction is
natural under exact functors, with the induced exact comparison on Freyd
groups taking representables to representables.

A double row \(W\) consists of two rows \(A\to B\xrightarrow{f_e}C\),
\(e=1,2\), with specified equivalences from the same object \(A\) to the
two fibers. Write \(D_e=\operatorname{coker}h_{f_e}\). The boundary and
defect formulas are \[
\partial[D_e]=[A]-[B]+[C],\qquad
\partial[h_V]=[\Sigma^{-1}V]+[V],\qquad
\Delta(W)=[\operatorname{im}h_{f_1}]-[\operatorname{im}h_{f_2}]=[D_2]-[D_1].
\] Every finitely presented functor is the defect of such a row, by
taking the fiber of the morphism in a presentation by representables.
For a formal difference of defects with zero boundary, take the direct
sum on each side. Adding split rows first makes the outside terms agree.
The relation in the split Grothendieck group then gives a stable
equivalence of the middle terms; a further common split summand realizes
that equivalence. Hence every element in the image of \(\theta\) admits
a representative by double rows. All the compression and additivity
arguments below are made in this full target group. No injectivity
statement about ordinary \(K_1\) after enlargement to all perfect point
values is needed.

\section{2. A nonzero class at every odd prime and every target
level}\label{a-nonzero-class-at-every-odd-prime-and-every-target-level}

Put \(h_0=q/\gcd(q,d)\), \(D_0=dh_0\), and \(M=R/p\). The
\href{https://people.math.rochester.edu/faculty/doug/mypapers/obit.pdf\#page=5}{Adams
self-map at odd primes} gives \(v=v_1^{D_0/q}:\Sigma^{D_0}M\to M\). The
exponent is integral, and \(v\) acts invertibly on periodic complex
\(K\)-homology.

Use the two-cone description of local systems on \(S^{D_0+1}\), in which
the structure arrow has degree \(D_0\). Set \(E=(M,v)\), \(F=(M,0)\),
and \(T=(\operatorname{cofib}v,0)\). Using \(v\) as the underlying first
arrow gives the rows \(\Sigma^{D_0}E\to E\to T\) and
\(\Sigma^{D_0}F\to F\to T\). For the first row, the square defining the
structure on the cofiber factors through the identity arrow of
\(\Sigma^{D_0}M\). Its map on cofibers is therefore zero. The
interchange of the two \(D_0\)-fold suspensions has positive sign. For
the second row choose the zero commutativity homotopy. Denote the two
defects by \(D_E\) and \(D_F\), and form \[
z=\sum_{j=1}^{D_0}(-1)^j\big([h_{\Sigma^jE}]-[h_{\Sigma^jF}]\big)-[D_E]+[D_F].
\] The boundary of the alternating sum telescopes to
\([\Sigma^{D_0}E]-[E]-[\Sigma^{D_0}F]+[F]\), since \(D_0\) is even. This
is the boundary of \([D_E]-[D_F]\). By (P4), \(z\) comes from a class in
the original quotient.

For a sphere local system \((P,t)\), Bott periodicity identifies \(t\)
with a degree-zero operator on \(\pi_0(KU_p^\wedge\otimes_R P)\). Take
its stable image and then its \(\mathbb Z_p\)-length. On the finite
torsion modules in question, the stable image identifies with the direct
limit under the operator. Exactness of filtered direct limits therefore
makes the stable-image construction homological. Its
\href{https://homepages.math.uic.edu/~bshipley/krause.chicago.pdf\#page=18}{Freyd
extension} is exact, so length defines an additive detector on
\(G_{\rm F}\). The object \(T\) has zero \(KU\)-homology, so both
defects contribute zero. In the alternating sum the even suspensions of
\(E\) each contribute one; all other terms contribute zero. The detector
thus takes the value \(D_0/2\) on \(z\).

The passage to \(S^{d+1}\) uses the companion matrix. Replace \(P\) by
\(\bigoplus_{i=0}^{h_0-1}\Sigma^{di}P\); the first \(h_0-1\) edges are
identities and the final edge is \(t\). This is an exact functor on the
sphere local systems. After Bott normalization, the \(h_0\)-th power of
the new operator is the direct sum of \(h_0\) copies of the old
operator. The stable image is unchanged on passing to this power, so the
detector is multiplied by \(h_0\), also on the classes represented by
presentations.

Now push forward along the covering \(\pi:S^{d+1}\to X_{m,p}\). Pullback
of the pushforward is the direct sum of the \(p\) deck translates. Each
deck rotation of the sphere is homotopic to the identity. The resulting
class \(y_{p,m}\) in the original quotient satisfies \[
\boxed{\lambda_{p,m}(y_{p,m})=p\,h_0D_0/2=4mp h_0^2\ne0.}
\tag{P5}
\] Thus the identity return is nonzero; in fact the quotient contains an
infinite-order class. Every strict return has zero value under this
particular detector, because the lifted inclusion of covering spheres
obtained by adjoining zero coordinates is nullhomotopic. Vanishing of an
entire return requires the arguments for all double rows below.

\section{3. An associative algebra factorization of the specified
skeletal
map}\label{an-associative-algebra-factorization-of-the-specified-skeletal-map}

Write \(Y=X_{m,p}\), \(Y'=X_{m+g,p}\), \(e=d+8g\), and \(\Lambda=R[G]\).
Use the arrows and augmentation fibers \[
B=R[\Omega Y]\longrightarrow S=R[\Omega Y']\longrightarrow\Lambda,\qquad
I=\operatorname{fib}(B\to\Lambda),\quad J'=\operatorname{fib}(S\to\Lambda).
\] Powers denote tensor powers of bimodules over the indicated algebra.
For a spectrum \(F\), the notation \(F\ge b\) means that \(\pi_iF=0\)
for all \(i<b\).

\subsection{3.1. Connectivity from the Euler
triangle}\label{connectivity-from-the-euler-triangle}

Let \(\lambda:Y\to BG\), put \(\rho=\lambda^*\), and write
\(\mathcal L=R\otimes S^\chi\). The Euler cofiber sequence for the
representation sphere is
\(R\otimes\Sigma^\infty_+S(b\chi)\to R\to\mathcal L^b\). The Euler
comparison needed here identifies the fiber of the
induction--restriction unit with the Euler twist, naturally in the
module \(V\) and compatibly with right multiplication on the regular
module. In the fiberwise two-hemisphere pushout, cancelling the common
identity component gives the triangle \[
I\otimes_B V\simeq\Sigma^{-2}\rho\mathcal L^{4m+1}\otimes_R V
\longrightarrow V\longrightarrow\rho\lambda_! V .
\tag{P6}
\] To see the comparison at the required level of naturality, use the
homotopy pullback of \(\lambda\) along itself. On this pullback, pushing
forward the local system pulled back from the first projection computes
\(\rho\lambda_!V\) on the second projection. The complex line generated
by the tautological unit section splits off from \(b\chi\) over \(Y_b\).
Use the two poles given by that section and its negative, and the
equatorial section given by multiplication by \(\sqrt{-1}\). After
pushing down the two hemispheres, their equator gives the source
\(V\oplus(\Sigma^{-2}\rho\mathcal L^b\otimes_R V)\) and each hemisphere
gives a copy of \(V\). The two gluing rows are \((1,0)\) and \((1,t)\),
up to the cofiber sign convention. Cancelling the common identity term
yields (P6), with the unit induced by a pole. This construction uses
natural maps of local systems; hence when evaluated on the regular
module it also respects the full right action, including its coherent
homotopies.

After taking the value at a point, the twist is suspension by \(d\). The
first map is the structure operator \(t\) on the covering sphere, with
one orientation convention used throughout. On the regular module the
right-multiplication naturality gives \(I^i\simeq\Sigma^{di}B\) as right
\(B\)-modules. The source level gives the bound \((J')^w\ge ew\) by the
same comparison there. First form the right-module mapping spectrum and
then take sections over \(Y\) for the left action. The dimension of
\(Y\) is \(d+1\), so \[
T(i,w)=\operatorname{map}_{B,B}(I^i,(J')^w)\ \ge\ ew-di-(d+1).
\tag{P7}
\] For the \(G\)-grading by loop components, the grading-preserving
mapping spectrum is a direct summand of the full mapping spectrum. In
the two-sided bar construction, group terms according to the quotient of
their output and input degrees. All structure maps preserve these groups
because \(G\) is abelian. The grading has finitely many components, so
the finite direct sum commutes with the limit. This comparison requires
no division by \(p\).

\subsection{3.2. The fixed algebra-cell
model}\label{the-fixed-algebra-cell-model}

Work in
\(\mathcal H=\operatorname{Fun}(\mathbb N\times\mathbb N^{\rm op},\operatorname{Mod}_R)\),
with Day convolution for addition. Let \(F_{i,w}\) denote the free
object at \((i,w)\), and let \(\epsilon\) evaluate the second coordinate
at zero. Put \(U(i,w)=R\) for \(i\ge w\) and \(U(i,w)=0\) otherwise.
Form the powers on the two sides simultaneously in the arrow category of
bimodules, using
\href{https://arxiv.org/pdf/2202.06833\#page=16}{monoidal filtration,
Proposition 1.5}. This gives compatible associative-algebra arrows
\(U\to T\), also in the graded setting.

The fixed-cell input is a model \(U\to C\) depending on \(s\) but
independent of \(T\). Its cell attaching datum at step \(\ell\) is \[
F_{s\ell,w_\ell}M_\ell,\qquad w_\ell=(s-1)\ell+1,\qquad
M_\ell=C_{\ell-1}(s\ell,0).
\] The evaluation comparison for the fixed-cell construction follows
from the interval resolution \[
 \bigoplus_{j\ge0}F_{j+1,j}\longrightarrow
 \bigoplus_{j\ge0}F_{j,j}\longrightarrow U,
\] whose first arrow is the difference of the two standard edge maps. At
\((i,w)\) with \(w\le i\), it is the augmented chain complex of the
interval with vertices \(w,\ldots,i\); for \(w>i\), it is zero. The
resulting formula is \[
 (F_{A,B}\otimes U)(i,w)\simeq
 \begin{cases}R & i\ge A,\quad w\le B+i-A,\\
 0 & \text{otherwise.}\end{cases}
\] In an associative attachment to a preceding algebra \(V\), with
boundary object \(X\), the successive word-length quotients have \(r\)
copies of \(\Sigma X\) separated by \(r+1\) copies of \(V\). They result
by filtering the free attachment by the number of cone factors, with
boundaries supplied by the proper faces of the tensor cube. Inductively
a word of length \(r\) in earlier letters, with sum of indices \(k\),
has associated factors \[
F_{sk,(s-1)k+r}\otimes U^{\otimes(r+1)}\otimes_R
 \bigotimes_{\nu=1}^r\Sigma M_{j_\nu},
 \qquad k=\sum_\nu j_\nu.
\] Resolve \(r\) of the \(U\)'s by the interval resolution and keep the
final \(U\). Omitting coefficient spectra and suspensions, the resulting
terms are \(F_{sk+b,(s-1)k+r+b-h}\otimes U\) with \(0\le h\le r\) and
\(b\ge h\). At first index \(s\ell\), terms with \(b>s(\ell-k)\) vanish,
while the others are constant in the second index for
\(0\le w\le s\ell-k+r-h\). For \(k<\ell\) this range contains
\(w_\ell\); for \(k=\ell\) one has \(b=h=0\) and \(r\ge1\), which gives
the same conclusion. Terms with \(k>\ell\) vanish. The comparison of the
two evaluations is therefore an equivalence on each term of a finite
filtration at the first index \(s\ell\), hence on the whole value.

Thus the fixed-cell comparison identifies the value at
\((s\ell,w_\ell)\) with the value at \((s\ell,0)\) before the
attachment. This provides the lift of the boundary to weight \(w_\ell\).
Attach one associative algebra cell along the free algebra on the
indicated boundary, making that arrow null. The free cells of \(M_\ell\)
lie in \([0,2\ell-2]\): after applying \(\epsilon\), an old word of
length \(r\) with sum of indices \(k\) has top degree at most \(2k-r\).
If \(k=\ell\), the word has at least two letters; any other nonempty
word has \(k<\ell\). At step \(\ell\), the entire value at first index
\(s\ell\) is killed. Since the jumps in \(\epsilon C\) occur only at
multiples of \(s\), one obtains the underlying unital object \[
\epsilon C\simeq\operatorname{cofib}(F_s\to F_0).
\] For an already specified algebra arrow at step \(\ell-1\), the space
of its extensions at step \(\ell\) is the space of nullhomotopies of the
induced map \(M_\ell\to T(s\ell,w_\ell)\). This description retains the
extension spaces needed for the parameterized comparison in \S{}4.

The definition \(s=2+\lfloor m/g\rfloor\) gives \[
e(s-1)-ds=8\bigl(g(s-1)-m\bigr)\ge8,\qquad
T(s\ell,w_\ell)\ge 8\ell+8g-1\ge8\ell+7 .
\tag{P8}
\] The cell bounds and (P8) give an extension at each step, and these
choices yield \(C\to T\) by passage to the colimit of the cell stages.
Apply the strong monoidal left adjoint specified on free objects by
\(F_iV\mapsto I^i\otimes_R V\). The resulting factorization in graded
associative algebras is \[
B\longrightarrow D\longrightarrow S,\qquad
D\simeq\operatorname{cofib}(I^s\to B)
\quad\text{as a unital graded }B\text{-bimodule}.
\tag{P9}
\] Denote this left adjoint by \(L_I\). On free objects it is strong
monoidal by \(I^i\otimes_B I^j\simeq I^{i+j}\); separate preservation of
colimits extends the equivalence to Day convolution. Its right adjoint
sends \(S\) to \(\epsilon T\), with the convolution multiplication
already used to construct \(U\to T\). Hence the algebra arrow
\(\epsilon C\to\epsilon T\) gives \(D=L_I(\epsilon C)\to S\) in the
category of unital associative algebras in \(B\)-bimodules. In degree
zero the unit corresponds to the specified arrow \(B\to S\). The fibers
between adjacent stages are \(I^i\otimes_B\Lambda\), with point values
\(\Sigma^{di}R^{\oplus p}\). As \(R\)-modules, the stages split
successively from low to high: the top cell of the preceding stage is
below the suspension degree of the new fiber. Each homogeneous component
contains a degree-zero unit coming from a loop. Left or right
multiplication by such a unit gives an equivalence. With \(D_{\rm id}\)
denoting the identity component, this gives \[
D_{\rm id}\simeq\bigoplus_{i=0}^{s-1}\Sigma^{di}R
\quad\text{as an }R\text{-module},\qquad
D\simeq D_{\rm id}^{\oplus p}
\quad\text{as a left or right }D_{\rm id}\text{-module}.
\tag{P10}
\] The first equivalence can also be obtained from the component
equivalences, integral homology, and the lowest-degree Hurewicz theorem.
The splittings are module equivalences and do not specify a splitting of
the multiplication.

For a \(D\)-module \(V\), the action retracts \(V\to D\otimes_B V\). The
triangle of (P9) then makes \(I^s\otimes_B V\to V\) null. Iteration of
(P6) identifies this at a point on the covering sphere with \(t^s=0\). A
nullhomotopy can therefore be chosen separately at each of the three
vertices of a double row.

\subsection{3.3. Reduction without the covering
comparison}\label{reduction-without-the-covering-comparison}

An arbitrary double row restricted from \(Y'\) first gives a
\(D\)-module double row by (P9). The absolute reduction in Appendix B
represents its difference by a \(D\)-module double row with integral
homology supported in \([0,a]\). This does not give a splitting on the
cover. For the sharper comparison, we preserve such a splitting by the
separate relative argument of \S{}\S{}4--5.

\section{4. Covering-space comparison at the original source
dimension}\label{covering-space-comparison-at-the-original-source-dimension}

A splitting at a single point is insufficient for the compression. An
induced source, restricted to that point, contains all the summands
\(\Sigma^{di}R/p^c\), and a surjection in the lowest degree does not
control all of them. We work instead over \(D_{\rm id}\). The comparison
below takes place in the \(D_{\rm id}\)-module category, rather than
only in the underlying \(R\)-module category.

\textbf{Covering-space comparison lemma.} For a diagram obtained by
restriction from \(S\)-modules, restriction along \(D_{\rm id}\) is
naturally equivalent to the point-value diagram regarded as a
\(D_{\rm id}\)-module diagram via \(D_{\rm id}\to R\). For each
\(g_0\in G\), under this trivialization and its translate by the deck
transformation, the action map from \(D_{g_0}\otimes_{D_{\rm id}}(-)\)
is homotopic to the map induced by transport by \(g_0\) on point values.
These homotopies hold individually in the \(D_{\rm id}\)-module
category. No multiplicative coherence of the full family over \(BG\) is
asserted or needed.

\subsection{4.1. Retaining all
basepoints}\label{retaining-all-basepoints}

Let \(K=S^{d+1}\) and \(K'=S^{e+1}\) denote the covers, and choose
points \(x_i=i x\) in \(K\), indexed by \(i\in G\). Send a graded module
\(V\) to the matrix \(\widetilde V\) with entry \(V_{i^{-1}j}\) from
label \(i\) to label \(j\), with composition ordered accordingly. Matrix
tensor products sum over intermediate labels. For each pair of
endpoints, the intermediate labels correspond bijectively to
factorizations of the total degree into two degrees. This functor is
therefore strong monoidal, colimit-preserving, and exact. The bar
construction shows that it preserves relative tensor products. The
matrix algebra \(\widetilde\Lambda\), with one copy of \(R\) in every
entry, is denoted by \(Q\). By path lifting, \(\widetilde B\) is the
path-spectrum category on the chosen points in \(K\). The construction
retains the loop grading, multiplication, and the chosen map \(U\to C\).

For each continuous map \(f:K\to K'\), let the \((i,j)\)-entry of
\(\mathcal S(f)\) be the free \(R\)-module spectrum on the space of
paths from \(f(x_i)\) to \(f(x_j)\) in \(K'\). All labels are retained
even when some images coincide. At the actual inclusion by adjoining
zero coordinates, denoted by \(\iota\), we have
\(\mathcal S(\iota)=\widetilde S\). There are canonical maps \[
\widetilde B\longrightarrow\mathcal S(f)\longrightarrow Q
\] that vary coherently with \(f\). The two-endpoint path space is the
homotopy pullback of endpoint evaluation along \((f(x_i),f(x_j))\).
Comparisons along a path of parameters are given by composing at the two
endpoints with the endpoint paths; the higher comparisons come from the
path groupoid. Equivalently, one applies free \(R\)-linearization
pointwise to the universal family over the mapping space. This
construction retains the map from \(\widetilde B\). Separate choices of
equivalences of individual loop spectra would not suffice.

\subsection{4.2. Connectivity for paths and disks of
choices}\label{connectivity-for-paths-and-disks-of-choices}

Set \(\widetilde I=\operatorname{fib}(\widetilde B\to Q)\) and
\(J_f=\operatorname{fib}(\mathcal S(f)\to Q)\). As in (P7), form in the
matrix category \[
T_f(i,w)=\operatorname{map}_{\widetilde B,\widetilde B}
       (\widetilde I^{\,i},J_f^{\,w}).
\] Evaluation at a single label gives an equivalence between the module
categories of \(\widetilde B\) and \(R[\Omega K]\), since the labels are
connected by invertible paths. Applying the equivalence on both sides of
a bimodule preserves balanced tensor products. The analogous equivalence
holds on the target. At the chosen label, the two augmentations become
the augmentations of the loop algebras of the covering spheres to \(R\).
The right-module shift is thus still \(di\), the target is still
\(ew\)-connective, and taking sections for the left action still costs
at most \(d+1\) degrees. The estimate holds for every \(f\), with no
equivariance assumption. Consequently, \[
\operatorname{map}_R(M_\ell,T_f(s\ell,w_\ell))
\ge (8\ell+7)-(2\ell-2)=6\ell+9.
\tag{P11}
\]

The spaces of extensions of \(U\to T_f\) along \(U\to C\) form a family
of spaces over the mapping space. Extensions in this family can be
chosen along paths and over disks with prescribed boundary data. At step
\(\ell\), suppose the first \(\ell-1\) steps have been chosen over the
parameter disk, and step \(\ell\) has been chosen over its boundary. The
remaining problem is to choose the family of nullhomotopies for the
\(\ell\)-th attaching map with the prescribed boundary values. By (P11),
the corresponding space of nullhomotopies is nonempty and at least
simply connected. A fibration model of the family over the disk
therefore gives the relative lift in dimensions at most two. Iterating
these choices and taking their compatible limit yields a family of
algebra maps to \(T_f\), since \(C\) itself is the colimit of the
attachment stages. Pointwise existence of nullhomotopies alone is not
used as a substitute for a family of nullhomotopies.

At \(\iota\) use the matrix version of the choice in (P9). It defines an
extension in the family just described: the matrix functor applied to
\(I^i\), \((J')^w\), and their multiplications gives a compatible map
from the graded \(T\) to \(T_\iota\). At the constant map \(c_y\),
choose the factorization \(\widetilde D\to Q\to\mathcal S(c_y)\), where
the second map uses constant paths. The first map is the matrix version
of \(D\to S\to\Lambda\). To check compatibility with the attaching
choices, first replace the target by \(Q\). All target entries at
\(w_\ell>0\) are then zero, so the corresponding extension space is
contractible. Constant paths carry this extension to
\(\mathcal S(c_y)\). These choices form a family as \(y\) varies. Both
endpoint choices use the same \(C\) as in (P9), so the source of the
resulting family of maps is the fixed algebra \(\widetilde D\).

\subsection{4.3. Homotopy for each deck
transformation}\label{homotopy-for-each-deck-transformation}

Given a diagram \(W\) on \(Y'\), evaluate \(\pi'^*W\) at the points
\(f(x_i)\) over the parameter space. This is a diagram of
\(\mathcal S(f)\)-modules and, by restriction along the maps above, a
family of diagrams of \(\widetilde D\)-modules. A path from \(\iota\) to
\(c_y\), equipped with an extension, identifies the original matrix
module diagram with the constant diagram obtained via \(Q\). The
identification is natural simultaneously in the maps and homotopies of
\(W\). At the identity label it gives the required
\(D_{\rm id}\)-trivialization.

For a deck transformation \(g_0\), translate the source and target and
relabel to obtain a path from \(\iota\) to \(c_{g_0y}\). The initial
choice comes from the graded map and is therefore compatible with
relabeling. Append a path of constant maps from \(g_0y\) to \(y\), with
its constant-path extension from \S{}4.2. The two resulting paths from
\(\iota\) to \(c_y\) are homotopic relative to their endpoints in
\(\operatorname{Map}(K,K')\). Indeed, evaluation has fiber
\(\Omega^{d+1}S^{e+1}\) and \(e-d=8g\ge8\), so the mapping space is
simply connected. By (P11), the homotopy lifts to the space with
extension data. On modules, the path of constant maps acts by transport
in \(\pi'^*W\) along \(g_0y\to y\); under projection this is the
corresponding group element, with a possible uniform inversion according
to the left-right convention.

For a \(D\)-module, its matrix module has the same point value at each
label, and the \((i,j)\)-structure map is given by the action of
\(D_{i^{-1}j}\). Translation of the labels comes with the identity
identification. Evaluation at the identity label gives an equivalence
between \(\widetilde D\)-modules and \(D_{\rm id}\)-modules, because the
homogeneous units in (P10) provide invertible maps between labels. The
inverse sends \(V\) to the module with entries
\(D_i\otimes_{D_{\rm id}}V\). The identity identification after
relabeling therefore gives the action map
\(D_{g_0}\otimes_{D_{\rm id}}V\to V\) at the identity label. The disk
comparison identifies this map, in the constant trivialization, with
transport on point values. This proves the lemma.

\section{5. Relative compression from the covering-space
comparison}\label{relative-compression-from-the-covering-space-comparison}

\subsection{5.1. An additive valuation in the full
group}\label{an-additive-valuation-in-the-full-group}

Let \(F\) be restriction of \(D\)-modules along \(D_{\rm id}\), and
consider only modules with perfect torsion underlying \(R\)-modules. In
calculating defects, first restrict along \(B\to D\) to \(Y\). Let
\(G'\) be the quotient of \(G_{\rm F}\) by all differences of double
rows in which both \(D\)-module rows split after applying \(F\). These
differences form a subgroup: direct sum adds them and exchanging the
rows changes the sign.

Freely adjoin a symbol \(w(V)\) for each isomorphism class of objects.
For rows \(A\to B'\to C\xrightarrow{\delta}\Sigma A\) that split after
applying \(F\), impose \(w(A)+w(C)-w(B')=[\operatorname{im}h_\delta]\).
The map from \(G'\) to the resulting group is injective. If the object
parts of a finite sum of relations cancel, take direct sums separately
over the positive and negative terms and add split rows to align the
first and last terms. The remaining object relations then identify the
middle terms after rearrangement, so the difference is one of the
double-row differences already killed in \(G'\). Define \[
b(\delta)=w(A)+w(C)-w(B')-[\operatorname{im}h_\delta].
\] The difference of the two \(b\)-values for a double row is the image
of its \(\Delta\) in this group. Pullback along \(u:C'\to C\) gives \[
b(\delta)=b(\delta u)+b(\gamma),\qquad
\gamma:C\to\Sigma\operatorname{fib}(f,-u),\quad
(f,-u):B'\oplus C'\to C .
\tag{P12}
\] The defect identity is the short exact sequence that identifies the
quotient of \(\operatorname{im}h_\delta\) by
\(\operatorname{im}h_{\delta u}\) with \(\operatorname{im}h_\gamma\). If
\(Fu\) is a split epimorphism, \(b(\gamma)=0\). Dually, if \(Fv\) is a
split monomorphism for \(v:A\to A'\), pushout gives
\(b(\delta)=b((\Sigma v)\delta)\). The corresponding defect identity
follows by taking common kernels in
\(\operatorname{im}h_\delta=\ker h_{\Sigma(A\to B')}\).

\subsection{5.2. Matrices of free modules and torsion
nilpotence}\label{matrices-of-free-modules-and-torsion-nilpotence}

Write \(P(V)=D\otimes_{D_{\rm id}}FV\). Induction is also coinduction:
multiplication followed by projection to \(D_{\rm id}\) pairs \(D_i\)
and \(D_{i^{-1}}\) as mutually inverse invertible bimodules, so the
componentwise pairings give
\(D\otimes_{D_{\rm id}}(-)\simeq\operatorname{map}_{D_{\rm id}}(D,-)\).
After applying \(F\), the counit \(j:P(C)\to C\) and unit
\(v:A\to P(A)\) are respectively a split epimorphism and a split
monomorphism. By (P12), \[
 b(\delta)=b\big((\Sigma v)\delta j\big).
\tag{P13}
\] If \(FV\) is trivialized as the point value \(V_*\) via
\(D_{\rm id}\to R\), then \(P(V)\) is the restriction of
\(\Lambda\otimes_R V_*\) along \(D\to\Lambda\). The natural comparison
is an equivalence on each component by the homogeneous units.

For rows obtained from \(S\), \S{}4 identifies the connecting map on the
right of (P13) with the restriction of an actual map between free
\(\Lambda\)-modules. By the induction adjunction, it suffices to check
the \(D_{\rm id}\)-module maps from the identity summand to each
summand. They are \(\delta_*g_{C,*}^{\,i}\), \(0\le i<p\), where
\(g_{C,*}\) is the action of a generating loop on the point value.
Replacing the generator by its inverse does not affect the argument. The
point value \(C_*\) need not first be equipped with a \(G\)-action
carrying all higher coherences. A map between free \(\Lambda\)-modules
is determined by this column of point-value maps.

For any row of actual \(\Lambda\)-modules, we next prove
\(b(\delta)=b(\underline{\delta_*})\), with the underline denoting
trivial action. Put \(z=g_C-1\), a \(\Lambda\)-linear map. Compactness
and vanishing after inverting \(p\) give \(p^c1_{C_*}=0\) for some
\(c\). Since \(z_*^p\) is divisible by \(p\), it follows that
\(z_*^{pc}=0\). Apply (P12) successively to \(\delta z^r\) with \(u=z\).
The residual maps \(\gamma_r\) satisfy \(\gamma_r z=0\). All entries of
the column of the free matrix for \(\gamma_r\) are accordingly equal to
\(\gamma_{r,*}\), since \(g_C=1+z\). By (P13),
\(b(\gamma_r)=b(\underline{\gamma_{r,*}})\). Carry out the same
recursion on point values with \(z_*\), then give the terms trivial
action. Both final terms split after applying \(F\): \(\Lambda\)-modules
restrict along \(D_{\rm id}\) via \(R\), and the final point-value map
is zero. Summing the identities proves the equality.

Apply the equality to the whole free matrix in (P13). Its point-value
map is \(j_*\) followed by \(\delta_*\) and then \(\Sigma v_*\); the two
outer maps are respectively a split epimorphism and a split
monomorphism. Another application of (P12) and the pushout identity
gives \[
 b(\delta)=b(\underline{\delta_*})\qquad(\text{the original row comes from }S).
\tag{P14}
\] Subtracting the values for the two rows gives zero on the right in
the full group, by the vanishing of the point case of \(J\). Injectivity
from \S{}5.1 now shows that the original value is represented by a double
row of actual \(D\)-modules that splits row by row after applying \(F\).
No compression has yet been performed.

The point-value assertion used here is proved in Appendix A.

\subsection{5.3. Splitting survives taking simultaneous
fibers}\label{splitting-survives-taking-simultaneous-fibers}

Shift the three objects together so that their homology lies in
\([0,b_0]\), with \(b_0>a\). Choose \(p^c\) annihilating the
lowest-degree integral homology of all three objects, and write
\(M_c=R/p^c\), \(P=D\otimes_R M_c\), and
\(P_1=D_{\rm id}\otimes_R M_c\). For each \(V=A,C\), choose a map
\(P_V\to V\) from a finite sum of copies of \(P\) that is surjective on
\([P,-]_D\). By the free-module adjunction, the group to be generated is
the finite group \([M_c,V]_R\). The lowest-degree Hurewicz map and the
Moore cofiber sequence give surjectivity on \(H_0\). Importantly, the
same construction gives \[
[P_1,FP_V]_{D_{\rm id}}\twoheadrightarrow[P_1,FV]_{D_{\rm id}},
\qquad FP\simeq P_1^{\oplus p}.
\tag{P15}
\] The first assertion follows from adjunction. A splitting only at a
point would not give this condition.

Lift \(P_C\to C\) along each of the two last maps, using the splitting
on point values and the free-module adjunction. Combining this lift with
\(P_A\to A\) gives a map from the split row
\(P_A\to P_A\oplus P_C\to P_C\) to each original row. Both middle maps
are surjective on \([P,-]_D\). We have
\([P,P]_D\simeq(\mathbb Z/p^c)[G]^{\rm op}\): (P10) and \(\pi_1 R=0\) at
odd primes give \(\pi_1P=0\). This is a local ring with maximal ideal
generated by \(p\) and \(g-1\). Any two surjections from free modules of
the same rank onto the same module agree up to change of basis. To see
this, first choose the change of basis modulo the maximal ideal, and
then lift each column of the remaining error inside the ideal. Thus an
actual equivalence and homotopy identify the two middle maps.
Transporting the second split row gives a simultaneous map to the
original double row.

Over \(D_{\rm id}\), choose a splitting for each lower row separately. A
map between upper and lower split rows is described by its two endpoint
maps and an off-diagonal entry \(FP_C\to FA\), which includes the
contribution of the chosen commutativity homotopy. By (P15), the
off-diagonal entry factors through \(FP_A\). An upper triangular change
of basis on the upper middle term eliminates it. Thus each row of the
columnwise fiber still splits after applying \(F\). The homology of the
fiber is in \([0,\max(b_0-1,a)]\). By full double-row additivity the
split source contributes zero, so the new value is the negative of the
old value. Exchanging the rows restores the sign. After finitely many
iterations we obtain \[
\theta(\operatorname{im}r_{m,m+g}^{(p)})
\subseteq
\left\{\Delta_Y(W_1)\ \middle|\
\begin{array}{l}
W_1\text{ is an actual double row},\\ \text{its three objects have integral homology in }[0,a],\\
\text{the two rows split separately on the covering sphere},\\
t_V^s=0\quad(V=A,B',C)\text{ at one point}
\end{array}\right\}.
\tag{P16}
\] Restriction to the covering sphere is induced by
\(R[\Omega K]\to D_{\rm id}\), so the splittings are splittings of the
actual rows on the cover. Nilpotence follows from (P9). The inclusion is
one-way; the compressed representatives need not themselves come from
the deeper layer.

The full additivity statement used here is proved in Appendix A.

\section{6. Integral-coefficient starting point and three transition
maps}\label{integral-coefficient-starting-point-and-three-transition-maps}

We prove that every value on the right of (P16) vanishes under (P3). The
version without splitting instead uses the compression of \S{}3.3. Let
\(W_1\) be a representative and \(X=H\otimes_R W_1\). Assume
\(q\ge d+4\), and put \(r=q-1\). The first possible positive stable stem
is in degree \(r\).

\textbf{Starting point \(u=0\).} Use the descending filtration
\(X_i=\tau_{\ge i}X\) of the \(H\)-system, lifting each finite torsion
group in a single degree to a Moore system. For Moore objects
concentrated in the same homological degree, the fiber of coefficient
comparison at a point is at least \((r-1)\)-connective. The classifying
space of automorphisms is sufficiently connected over the corresponding
discrete automorphism group to lift its action over a base of dimension
\(d+1\). When attaching from high to low, the source has top cell in
degree \(i+1\) and the target is \((i+2)\)-connective, so the connecting
map lifts. If the \(i\)-th stage of the target filtration is
\((i-h)\)-connective, the coefficient-comparison fiber of the filtered
mapping spectrum has \[
\text{connectivity}\ \ge r-1-(d+1)-h=q-d-3-h.
\tag{P17}
\] The source filtration has finitely many free filtered quotients
\(F_iP_i\), with cells of \(P_i\) in degrees \([i,i+1]\). Mapping out of
such a quotient amounts to mapping \(P_i\) into stage \(i\) of the
target. This accounts for the bound.

For \(h=0\) the comparison is an isomorphism on \(\pi_0\). An \(H\)-map
induces a filtered map by functoriality of connective truncation, and
its lift is unique in the homotopy category. Taking the total objects
defines an additive functor \(L_{\mathrm{int}}\). For a triangle
\(A\to B'\to C\), lift the last map first. The stage-\(i\) fiber is
\((i-1)\)-connective. The surjectivity for \(h=1\) therefore lifts the
comparison map
\(A_\bullet\to\operatorname{fib}(B'_\bullet\to C_\bullet)\). It is an
equivalence on total objects by conservativity of integral coefficients
on bounded-below modules. Uniqueness for \(h=0\) identifies the first
map. The two rows use the same three lifted objects. This produces an
actual double row \(W_0\) and a specified integral-coefficient
equivalence of whole diagrams.

The functor \(V\mapsto h_{L_{\mathrm{int}} V}\) is homological and
therefore extends exactly to the full Freyd category. The category of
\(H\)-systems with perfect torsion point values has a bounded pointwise
Postnikov structure. Its heart consists of \(G\)-representations on
finite \(p\)-primary groups, with the trivial \(k\) as its sole simple
object. The \href{https://arxiv.org/abs/1212.5232}{theorem of the heart}
and \href{https://link.springer.com/chapter/10.1007/BFb0067053}{Quillen
d\'{e}vissage} show that its ordinary \(K_1\) is generated by actual
automorphisms. The difference for the two rows of \(X\) is consequently
zero in the full group. Applying the exact extension gives \[
H\otimes_R W_0\simeq X,\qquad \Delta_Y(W_0)=0 .
\tag{P18}
\]

\textbf{Additional filtration data.} At one point the filtration of each
object of \(W_0\) splits into Moore layers concentrated in individual
homological degrees: every connecting map has source of top cell degree
\(i+1\) and \((i+2)\)-connective target. The transition map \(t\) on the
covering sphere respects the filtration. The block \(i\to l\) is absent
when \(l<i\), and it vanishes when \(i\le l<i+d\). Indeed,
\(1\le i+d-l\le d\), so the two Moore cofiber sequences use only
positive stable stems through degree \(d+1<r\). One can choose a
filtered homotopy and a factorization \[
t^\sharp:\Sigma^d P_\bullet\to P_{\bullet+d}
\] of \(t\). Its \(s\)-fold composite raises the filtration by at least
\(sd>a\) and can be equipped with a nullhomotopy in that shifted
filtration. The row \(W_1\) carries only the three unfiltered
nullhomotopies of \(t^s\). Over the integral coefficients at a point,
the mapping space from \(\Sigma^{sd}P\) to \(P\) is contractible, since
\(sd>a\). Thus (P18) can retain these three unfiltered nullhomotopies.
No coherence of these nullhomotopies along the edges of the double row
is required.

\section{7. Mapping spectra for the two rows and the three
nullhomotopies}\label{mapping-spectra-for-the-two-rows-and-the-three-nullhomotopies}

We retain both exact rows, their common vertices, and the three
vertexwise nilpotence certificates throughout the deformation. The
filtration bounds below distinguish between a double row obtained from
(P16) and one to which only the unsplit width reduction applies.

\subsection{7.1. The two filtration
bounds}\label{the-two-filtration-bounds}

We use descending filtrations, that is, objects of
\(\operatorname{Fun}(\mathbb Z^{\mathrm{op}},\operatorname{Mod}_R)\),
with Day convolution. The free filtered object \(F_h V\) has value \(V\)
at indices \(i\le h\) and zero otherwise. Write
\(P\langle h\rangle_i=P_{i-h}\). Our diagram has three filtered local
systems on \(Y\), together with two rows \[
 A\xrightarrow{a_e}B'\xrightarrow{b_e}C,\qquad
 \eta_e:b_ea_e\simeq0,\qquad e=1,2 .
\] For the double rows under consideration, we require the induced
arrows from \(A\) to the two fibers of \(b_e\) to be equivalences after
passage to total objects; we do not require exactness at every filtered
level. Pull each vertex back to the covering sphere. At a point, retain
the transition \(t\), its filtered refinement \(t^\sharp\) from Section
6, the specified comparison between the two, and the specified
nullhomotopy of \((t^\sharp)^s\) in filtration shift \(sd\). These data
are imposed by homotopy pullbacks. A morphism includes the required
commutativity and comparison homotopies. Iterated composition is
restriction along the long edge in the diagram of composable arrows,
hence defines an exact functor on the corresponding stable diagram
categories. Passage to total objects retains the three unfiltered
nullhomotopies.

Reduce the common filtered \(H\)-diagram to \(k\), and denote the result
by \(\bar X\). Mapping spectra below are taken over \(k\); equivalently,
we can map from an \(H\)-diagram into a target tensored with \(k\). Let
\(G_h\) be the mapping spectrum from \(\bar X\) to
\(\bar X\langle h\rangle\) with all the preceding data. Let
\(\widehat E\) be the corresponding mapping spectrum of total diagrams,
retaining the unfiltered nullhomotopies. Set \(b=3\) for the
representatives in (P16) and \(b=4\) when only the unsplit width
reduction is used. Then \[
 \boxed{\quad
 G_h\ge-d-b-h,\qquad
 \operatorname{cofib}(G_h\to\widehat E)\le-h .
 \quad}
 \tag{P19}
\] Here \(T\ge l\) means \(\pi_iT=0\) for \(i<l\), and \(T\le u\) means
\(\pi_iT=0\) for \(i>u\).

\subsection{7.2. The graded
calculation}\label{the-graded-calculation}

Let \(M_h\) be the direct sum of the three filtered mapping spectra at a
point, with target shift \(h\). Let \(E_h\) record both rows and the
homotopies \(\eta_e\) on \(Y\), before the data concerning \(t^\sharp\)
and its power are imposed. For filtered mapping spectra
\(\mathcal M_h(U,V)\), \[
 \operatorname{gr}_h\mathcal M
 \simeq \bigoplus_i
 \operatorname{map}(\operatorname{gr}_i U,\operatorname{gr}_{i-h}V),
 \qquad
 \operatorname{gr}_h\mathcal M=
 \operatorname{cofib}(\mathcal M_{h-1}\to\mathcal M_h).
 \tag{P20}
\] Indeed, take the termwise cofiber of the two shifts of the target.
Its adjacent structure maps have canonical nullhomotopies. A descending
sequence is freely generated by its adjacent arrows, so this cofiber
splits as the sum of sequences supported at a single index. Mapping into
the summand supported at \(i\) only sees the \(i\)th graded piece of the
source. The same argument works for finite diagrams. Only finitely many
indices occur here.

The derived reduction to \(k\) of an integral torsion group in a single
homological degree occupies that degree and the next one. Thus
\(\operatorname{gr}_h M\) has homotopy in \([-1,1]-h\). Taking sections
over \(Y\) lowers the connectivity bound by at most \(d+1\). The two
rows have three vertices, four arrows, and two specified composite
nullhomotopies. The arrow and relation terms in the mapping spectrum
occur with one and two desuspensions, respectively. This gives
\(\operatorname{gr}_h E\) in \([-d-4,1]-h\) without the splitting
hypothesis.

For (P16), both rows split at a point of the cover. Their degreewise
integral homology sequences are therefore split exact there. The two
rows of each graded piece remain split exact after derived reduction to
\(k\). Between single split rows the pointwise mapping spectrum is
computed from the two ends and an off-diagonal term, without an
additional desuspension. The spectrum for both rows is the fiber of the
difference between the two restrictions to the three common vertices.
This contributes at most one desuspension, so \(\operatorname{gr}_h E\)
is in \([-d-3,1]-h\). The two splittings need not agree.

To impose the additional data, first require the commutativity homotopy
of the spherical transition to respect the filtration increase by \(d\),
and then impose compatibility with the specified nullhomotopy of its
\(s\)th power: \[
 \begin{aligned}
 E'_h&=\operatorname{fib}\left(E_h\to
   \Sigma^{-d-1}\operatorname{cofib}(M_{h-d}\to M_h)\right),\\
 G_h&=\operatorname{fib}\left(E'_h\to
   \Sigma^{-sd-1}M_{h-sd}\right).
 \end{aligned}
 \tag{P21}
\] For the first formula, the mapping spectrum of unrefined transition
diagrams is the fiber of the commutativity difference from \(M_h\) to
\(\Sigma^{-d}M_h\). The refined diagram instead uses the target
\(\Sigma^{-d}M_{h-d}\). Taking the pullback with the diagram over \(Y\)
gives the first formula in (P21). For the second, restrict to the long
edge in the diagram of the \(s\) composable transitions and compare the
given nullhomotopies on that edge. The comparison of nullhomotopies
contributes one more desuspension. All the additional terms in (P21) are
evaluated at a point.

On taking graded pieces, the first formula contributes \[
 \Sigma^{-d-2}\operatorname{cofib}
 \bigl(\operatorname{gr}_{h-d}M\to\operatorname{gr}_h M\bigr).
\] The two terms have ranges \([-d-3,-d-1]-h\) and \([-2,0]-h\). The
second formula contributes a term in \([-3,-1]-h\). Consequently \[
 \operatorname{gr}_h G\text{ has homotopy in }[-d-b,1]-h.
\] The original pointwise filtrations are finite, so \(G_h=0\) for
sufficiently small \(h\) and \(G_h=\widehat E\) for sufficiently large
\(h\), when all filtration restrictions have been relaxed. Summing the
graded bounds through index \(h\) gives the lower bound on \(G_h\), and
summing them from \(h+1\) onward gives the upper bound on the cofiber in
(P19).

\section{8. Finite square-zero
gluing}\label{finite-square-zero-gluing}

\subsection{8.1. The filtered coefficient
rings}\label{the-filtered-coefficient-rings}

From \(q\ge d+4\) and \(2\le s\le m+2<p\) we have \(L=ds+2<pq-2\) and
\(N<s<p\). In \(0<i<pq-2\), the odd-primary stable-stem calculation
gives a possible positive stem only at \(i=jq-1\), with one copy of
\(\mathbb F_p\) in each such stem. We use
\href{https://projecteuclid.org/journals/memoirs-of-the-college-of-science-university-of-kyoto-series-a-mathematics/volume-31/issue-3/p-primary-components-of-homotopy-groups-III-Stable-groups-of/10.1215/kjm/1250776856.pdf}{Toda's
calculation} in the form of
\href{https://www.math.okayama-u.ac.jp/mjou/mjou1-46/mjou_pdf/mjou_37/mjou_37_113.pdf\#page=9}{Theorem
2.7}. No splitting of the Postnikov invariants is assumed.

Put \(h_i=(q+1)i\). In filtered \(R\)-modules define the commutative
algebra and its truncations by \[
 \mathcal P=\bigoplus_{i\ge0}F_{h_i}
   \bigl(\tau_{\ge(q-1)i}R\bigr)\,u^i,\qquad
 \mathcal P_0=F_0H,\qquad
 \mathcal P_j=\tau_{\le jq-1}\mathcal P\quad(1\le j\le N).
 \tag{P22}
\] To construct the multiplication, consider the full subcategory of
weight-graded \(R\)-modules whose weight-\(i\) term is at least
\((q-1)i\)-connective. It is closed under tensor product. Its inclusion
has the lax monoidal right adjoint obtained by taking the indicated
connective cover in each weight. Apply it to \(R[u]\), put the
weight-\(i\) term in the free filtration at index \(h_i\), and take the
direct sum. The additivity of the indices \(h_i\) gives the claimed
multiplication. The truncation in (P22) is termwise. Let \(B_0=H\) and
\(B_j=\tau_{\le jq-1}R\). There is a filtered evaluation at \(u=0\) to
\(F_0B_j\). After forgetting the filtration by taking total objects,
there is an evaluation at \(u=1\) to \(B_j\) and a coefficient map to
\(B_j[u]\). These arrows are induced by the connective-cover maps and
polynomial evaluation. The total-object functor is the colimit over the
filtration, and is exact and strong monoidal.

Since \((j+1)(q-1)>jq-1\) in the given range, the fiber of the \(j\)th
truncation step is \[
 K_j=\bigoplus_{i=0}^{j}F_{h_i}\Sigma^{jq-1}k .
 \tag{P23}
\] It is concentrated in a single homotopy degree, and its action
factors through \(\mathcal P_0\). The evaluation at \(u=0\) uses only
the \(i=0\) summand; that at \(u=1\) after forgetting the filtration
adds all summands. Below degree \(jq-1\), the corresponding truncation
is \(\mathcal P_{j-1}\).

The single-degree step is a natural square-zero extension by the
Postnikov square-zero extension theorem
(\href{https://www.math.ias.edu/~lurie/papers/HA.pdf\#page=1346}{Lurie,
\emph{Higher Algebra}, 7.4.1.26--29}). Its hypotheses hold for the
pointwise \(t\)-structure on filtered modules: Day tensor preserves
colimits separately, tensor products of connective objects are
connective, and the unit is connective. The action on \(K_j\) factors
through \(\mathcal P_0\), so the square-zero square can be written \[
 \mathcal P_j\simeq
 \mathcal P_{j-1}\times_{\mathcal P_0\oplus\Sigma K_j}\mathcal P_0 .
 \tag{P24}
\] The arrows are induced by the derivation and the zero section. One
can first form the square with base \(\mathcal P_{j-1}\) and then use
the map \(\mathcal P_{j-1}\to\mathcal P_0\) through which the action
factors.

\subsection{8.2. Gluing the full
diagram}\label{gluing-the-full-diagram}

At a point, (P24) glues finite cell filtered modules with the reductions
occurring here. On shifted free filtered generators, the
mapping-spectrum comparison is the coefficient pullback itself.
Exactness extends the comparison to finite cones and retracts. For the
realization direction, start with two modules identified on the overlap.
Their common discrete reduction is a finite sum of shifted Moore
complexes on free filtered generators \(F_i\), by the pointwise
splitting in Section 6. Use the free-generator adjunction at an index
\(i\) in the lowest remaining degree. The maps from both sides to the
overlap admit compatible lifts of the chosen generators because their
coefficient fibers are positively connective. The generators define a
map of compatible pairs from free cells, with the specified overlap
homotopy. Take its cofiber in both corners, and lift the free relations
next. In the common discrete reduction this removes the selected Moore
summands. The finite free-cell presentation exhausts the reduction after
finitely many such steps. A bounded-below module whose discrete
reduction is zero is zero: at a lowest nonzero degree the
positive-connectivity coefficient fiber cannot contribute, and the
reduction detects that group. It follows, by reversing the finite
cofiber constructions, that the compatible pair glues. This argument
uses a finite-cell condition on the shared reduction; it does not assert
unrestricted descent for arbitrary modules over a ring pullback.

This comparison commutes with shifts, finite diagrams, passage to local
systems on \(Y\), and the homotopy pullbacks specifying the comparison
homotopies. Hence it glues the full diagram of Section 7 at once.
Exactness of each row is required only on total objects and is checked
pointwise there by conservativity.

For the obstruction degrees, let \(X\) be a diagram over a coefficient
algebra \(A\) and \(L'\) a positively connective \(A\)-module. The split
square-zero algebra can be written
\(A\oplus L'\simeq A\times_{A\oplus\Sigma L'}A\), both maps being zero
sections. Under the above comparison, a deformation with specified
reduction is an equivalence between two constant extensions of \(X\),
reducing to the identity. It has the form \(1+z\), with inverse \(1-z\),
and its homotopy class is parametrized by \([X,\Sigma L'\otimes_A X]\).
This description is natural in \(L'\) and additive in its direct-sum
decomposition. Specifying the reduction removes the need to quotient by
a change of identification. Applied to (P24), the obstruction to the
\(j\)th lift and the changes of choices once it exists have components
\[
 o_i\in\pi_{-jq-1}G_{h_i},\qquad
 z_i\in\pi_{-jq}G_{h_i},\qquad 0\le i\le j .
 \tag{P25}
\] For the obstruction one compares the derivation side with the
constant side, using the ideal \(\Sigma K_j\); modifying a gluing choice
uses one fewer suspension. A free filtered summand \(F_{h_i}\) gives
exactly the target shift in \(G_{h_i}\). At \(u=1\) the same calculation
uses \(\widehat E\), since only the three unfiltered nilpotence
homotopies remain. In every case the identification at the preceding
truncation stage is fixed.

\subsection{8.3. Fixing both endpoints}\label{fixing-both-endpoints}

Start from the common filtered \(\mathcal P_0\)-diagram. At \(u=0\) fix
the filtered \(W_0\) of Section 6, and at \(u=1\) fix the unfiltered
\(W_1\), both at their corresponding truncations. Suppose the lift has
been constructed through stage \(j-1\), with \(1\le j\le N\). The
required numerical condition is \[
 q\ge d+b+N-1.
 \tag{P26}
\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The fixed lift at \(u=0\) gives \(o_0=0\).
\item
  For \(0<i<j\), one has \[
   d+b+h_i\le d+b+(j-1)(q+1)\le jq.
  \] Thus the degree \(-jq-1\) is strictly below the lower bound in
  (P19), so \(o_i=0\).
\item
  The given lift at \(u=1\) kills the image of \(o_j\) in
  \(\pi_{-jq-1}\widehat E\). By (P19), the cofiber of
  \(G_{h_j}\to\widehat E\) is concentrated in degrees at most
  \(-h_j=-jq-j<-jq\). Therefore \[
   \pi_{-jq-1}G_{h_j}\hookrightarrow
   \pi_{-jq-1}\widehat E,\qquad
   \pi_{-jq}G_{h_j}\twoheadrightarrow\pi_{-jq}\widehat E .
  \] The injection kills \(o_j\). The resulting lift can first be
  adjusted by \(z_0\) to match the filtered \(u=0\) endpoint, then by
  \(z_j\) to match the unfiltered \(u=1\) endpoint. The surjection
  provides the second adjustment. Since \(j>0\), it leaves \(u=0\)
  fixed.
\end{enumerate}

This completes the finite induction. If \(N=0\), use the common diagram
without a gluing step. The stable-stem window gives
\(B_N\simeq\tau_{\le L}R\). Taking total objects and extending scalars
along \(\mathcal P_N\to B_N[u]\) yields an actual double row \(Z\)
satisfying \[
 Z(i)\simeq B_N\otimes_R W_i\quad(i=0,1),\qquad
 H[u]\otimes_{B_N[u]}Z\simeq X[u],\qquad
 t_V^s=0\quad(V=A,B',C).
 \tag{P27}
\] The second equivalence holds because every positive-weight
coefficient has zero reduction to \(H\); the map to the discrete
coefficient algebra factors through degree zero. The construction
retains the two specified fiber identifications and the three actual
vertexwise nullhomotopies.

\section{9. Recovery in the original automorphism
quotient}\label{recovery-in-the-original-automorphism-quotient}

\subsection{9.1. Lifting the rows and recovering
nilpotence}\label{lifting-the-rows-and-recovering-nilpotence}

First forget the three specified nullhomotopies. At a point the
\(H[u]\)-linearization is the constant extension of a finite sum of
Moore complexes, with integral homology in \([0,a]\). Lifting the lowest
free generators, taking their cofiber, and then lifting the resulting
free relations gives a finite free-cell presentation of the truncated
point value in degrees \([0,a+1]\). The fiber \(D'\) of
\(R[u]\to B_N[u]\) starts in degree \(ds+3\). Thus the fiber of the
pointwise mapping-spectrum comparison is at least \[
 ds+3-(a+1)=d+2
\] connective. Lift the attaching maps and then lift the local system
using its automorphism classifying space over the \((d+1)\)-dimensional
base. The required comparison is an equivalence through the relevant
degrees, and equivalences of the bounded-below point values are detected
by integral linearization. After taking sections over \(Y\), the
comparison fiber is still at least \(1\)-connective.

Lift the two last arrows and take their fibers. These fibers have the
same cell bound because their integral linearizations identify with the
original common first term. The two specified identifications with this
first term therefore lift. To compare the resulting double row with its
prescribed endpoint, compute its mapping spectrum by taking two
arrow-diagram mapping spectra over the maps of their three common
vertices, including the fibers at the first vertices. In the coefficient
comparison an arrow diagram lowers the connectivity bound from \(1\) to
\(0\). Crucially, the shared-vertex comparison fiber is still
\(1\)-connective; it is not a second arrow-diagram comparison. Taking
the fiber over this shared term therefore keeps the lower bound \(0\).
Surjectivity on \(\pi_0\) lifts each prescribed endpoint equivalence of
double rows, and integral linearization detects that the lifted
morphisms are equivalences. This gives a double row \(W(u)\) over
\(R[u]\), with the two endpoints \(W_0,W_1\).

At any vertex of \(W(u)\), let \(P\) be its point value. By (P27),
\(t^s\) factors through \(D'\otimes_{R[u]}P\). Naturality of
\(D'\to R[u]\) makes the \(v\)th iterate factor through
\((D')^{\otimes v}\otimes_{R[u]}P\). Choose \(v\) with \(3v>a+1\); then
\[
 sdv+a+1<(ds+3)v.
 \tag{P28}
\] The two sides are the upper cell degree of the suspended source and
the lower homotopy degree of the target of the factorization. Hence
\(t^{sv}=0\). There is no need to lift the three original \(s\)th-power
nullhomotopies one by one.

\subsection{9.2. The polynomial extension and the full
denominator}\label{the-polynomial-extension-and-the-full-denominator}

Set \(\mathcal E=\mathcal D(Y)\) and
\(\mathcal E[u]=\mathcal E\otimes\operatorname{Perf}(\mathbb S[u])\).
The natural exact functor \[
 \mathcal E[u]\longrightarrow
     \operatorname{Fun}(Y,\operatorname{Perf}R[u])
\] is fully faithful. Between constant extensions this follows from
pointwise perfectness and from computing sections over the finite CW
base: the finite cell computation commutes with scalar extension. It
follows for the thick subcategory generated by those extensions, which
is the essential image. Each point value \(P\) occurring above becomes
zero after inverting \(p\), because its integral linearization does and
detects the lowest nonzero degree of a bounded-below module. By
compactness a single power \(p^c\) kills its identity. The cofiber of
\(p^c\) on \(P\) contains \(P\) as a retract; perfectness expresses this
cofiber in the thick subcategory generated by \((R/p)[u]\).

Let \(U=\pi^*W(u)_V\) on the covering sphere at any of the three
vertices, and let \(\nu:S^{d+1}\to *\). The spherical form of (P6) gives
\[
 \Sigma^d U\xrightarrow{\tau}U\longrightarrow\nu^*\nu_!U.
\] At a point, \(\tau\) is the transition \(t\). On a sphere the
composite of any two pointwise-zero composable arrows is zero. Indeed,
choose relative lifts on the two closed hemispheres, take their external
product, and pull it back along the diagonal; the relative conditions
cover the diagonal. In particular \(\tau^{2sv}=0\). By iterating the
cofiber triangle, the cofiber of \(\tau^{2sv}\) is built by finite
triangles from shifts of \(\nu^*\nu_!U\), and \(U\) is a retract of this
cofiber. The colimit \(\nu_!U\), computed using the two hemispheres and
their equator, is thickly generated by \(P\) at a point. Consequently
\(U\) is thickly generated on the sphere by the constant \((R/p)[u]\).

Push forward along \(\pi\). The finite free \(G\)-cell filtration of the
covering sphere expresses
\(\lambda^*(R\otimes\Sigma^\infty_+S^{d+1})\otimes W(u)_V\) in the thick
subcategory generated by \(\pi_!U\). The diagonal section of the sphere
bundle exhibits \(W(u)_V\) as a retract. It follows that every vertex,
and therefore the entire actual double row, belongs to
\(\mathcal E[u]\).

The two evaluations on ordinary \(K_1(\mathcal E[u])\) agree modulo
actual automorphisms. The evaluation kernel \(NK_1\) is the reduced
\(K_0\) of the category of homotopy-nilpotent endomorphisms
(\href{https://arxiv.org/pdf/2211.05602\#page=11}{Sosnilo, Propositions
3.4 and 3.6}). Its characteristic map is represented by actual
automorphisms \(1-uf\). To identify the map, work on the two affine
charts of the projective line. On the coordinate-\(x\) chart, the
nilpotent pair \((V,f)\) is represented by the cofiber of
\(x-f:V[x]\to V[x]\). On the overlap \(u=x^{-1}\) this arrow is
\(x(1-uf)\) and is invertible. Comparison with \((V,0)\), represented by
the arrow \(x\), cancels the factor \(x\) and gives \(1-uf\) as the
gluing automorphism, up to the common boundary sign. The finite
geometric-series inverse makes \(1-uf\) an actual automorphism already
on the \(u\)-chart. Its evaluations contribute only actual object
automorphisms to the ordinary \(K_1\) denominator; no assertion that the
unquotiented evaluations are equal is needed.

Apply the Freyd sequence (P4) to the double row over \(\mathcal E[u]\)
and then evaluate at its endpoints. From (P18) we obtain, in the full
Freyd group of the original target, \[
 \Delta_Y(W_1)=\Delta_Y(W_0)=0 .
 \tag{P29}
\] In combination with (P16) and the injectivity of (P4), this proves
vanishing of the entire original return. For the split construction
\(b=3\), condition (P26) is \(N\le q-d-2\), which is the range in (P3).
The unsplit construction has \(b=4\) and requires \(N\le q-d-3\). Taking
\(g=1\) and applying the nonzero class (P5) also gives (P1): for
example, \(2p\ge9m+5\) implies \(q-d-1\ge m+2\) and \(q>d\), so
\(q(q-d-1)>d(m+2)\).

For the first-level result, \(m=g=1\) and \((d,s,a,L)=(8,3,16,26)\). At
the smallest prime in the statement, \(p=7\), one has \(q=12\), \(N=2\),
and (P26) holds with equality for \(b=3\). At every larger prime, the
inequality remains valid. Equivalently, \(24<q(q-9)\) for every prime
\(p\ge7\). Thus \(r_{1,2}^{(p)}=0\) in the original tower for all these
primes. Since (P5) gives a nonzero class at level \(1\), the first
cutoff is exactly \(2\). Every later return to the first level factors
through \(r_{1,2}^{(p)}\).

\section{Supporting constructions}\label{supporting-constructions}

The following arguments record the exact Freyd-group and
integral-coefficient comparisons used above.

\section{A. Defects, additivity, and ordinary width
reduction}\label{a.-defects-additivity-and-ordinary-width-reduction}

Write \(\mathcal G\) for the complete Freyd Grothendieck group of the
target, and apply every representable below after the fixed exact
restriction functor. For a first map \(a\) of a triangle write
\(\delta(a)=[\ker h_{\Sigma a}]\). For maps \(a,b\) in succession the
octahedral map \(c:\operatorname{cofib}(a)\to\operatorname{cofib}(ba)\)
satisfies \[
 \delta(a)+\delta(b)=\delta(ba)+\delta(c).
\] Indeed the sequence from \(\ker h_{\Sigma a}\) to
\(\ker h_{\Sigma ba}\) to \(\ker h_{\Sigma b}\) is exact, and the image
of the last group in \(h_{\Sigma\operatorname{cofib}(a)}\) is
\(\ker h_{\Sigma c}\). This follows from the octahedral factorization of
that third map. Taking classes gives the identity.

Consider one row \(A_i\xrightarrow{a_i}B_i\to C_i\) of a columnwise
triangle of double rows, where \(i=0,1,2\). Write \(u,v,w\) for the
leading vertical arrows at \(A,B,C\). Form \(D=B_0\amalg_{A_0}A_1\) and
write \(r:B_0\to D\), \(s:A_1\to D\), and \(h:D\to B_1\). The preceding
identity along the two paths from \(A_0\) to \(D\) gives
\(\delta(a_0)+\delta(r)=\delta(u)+\delta(s)\): the two maps to the
cofiber \(C_0\oplus A_2\) that enter the identity are split inclusions.
The paths through \(h\) give
\(\delta(r)+\delta(h)=\delta(v)+\delta(a_2)\) and
\(\delta(s)+\delta(h)=\delta(a_1)+\delta(w)\). Elimination yields \[
 \delta(a_0)+\delta(a_2)-\delta(a_1)
    =\delta(u)+\delta(w)-\delta(v).
\] The last expression is the same for both rows, so subtraction proves
double-row additivity in \(\mathcal G\). This proof uses actual fibers
and the short exact relations of the full functor category.

For the absolute width reduction in \S{}3.3, let
\(\Gamma([h,b])\subseteq\mathcal G\) be the group of double-row
differences for \(D\)-modules in the displayed integral-homology
interval. It is a group by direct sum and interchange of the rows. Fix
\(b\), set \(\mathcal G'=\mathcal G/\Gamma([b-a,b])\), and form the free
abelian group \(E\) of isomorphism classes of objects in that interval.
In the subgroup generated by \([A]+[C]-[B']\) from triangles in the
interval, send this relation to \(\delta(A\to B')\) in \(\mathcal G'\).
The map is well defined: direct-sum the positive and negative sides of
any relation separately, append split triangles on the two ends, and
rearrange the middle sums. The residual difference is that of a double
row in the same interval. Push out this subgroup inclusion along the
displayed map. The result contains \(\mathcal G'\) injectively, since a
relation with zero \(E\)-coordinate already has zero
\(\mathcal G'\)-coordinate. In the pushout the object generators give an
additive valuation \(w\) satisfying \[
 w(B')=w(A)+w(C)-\delta(A\to B').
\]

Extend this valuation downwards in homological degree. With lowest
degree \(h\), choose a map \(P\to V\) surjective on \(H_h\), with \(P\)
a finite sum of \(D\otimes_R\Sigma^h(R/p^c)\). The map exists by lifting
a generating set and its annihilating powers to the free modules. If
\(b-h>a\), both its cofiber \(Q\) and \(\Sigma P\) lie in \([h+1,b]\).
Define \[
 w_{\rm new}(V)=[h_{\Sigma P}]-w(\Sigma P)+w(Q)-\delta(P\to V).
\] The expression is independent of the chosen map. For two choices add
their sources, and compare along the inclusion of either summand by the
octahedral identity and the rotated triangle \(Q\to Q''\to\Sigma P'\);
the two extra defects add to \([h_{\Sigma P'}]\). To check a triangle
\(A\to B'\to C\), use source maps from \(P\) to \(A\) and \(P'\) to
\(B'\), hence the split source triangle \(P\to P\oplus P'\to P'\). All
three vertical maps surject on \(H_h\), since \(H_{h-1}A=0\). Form the
triangle of their cofibers. The single-row identity above and the
valuation on the cofiber row give the required relation after
substitution. A zero source recovers the former valuation on
\([h+1,b]\). Thus one can extend to the lower end of any given finite
interval. Every double row in the enlarged interval now has zero
difference in the pushout and hence in \(\mathcal G'\). Shifting a
double row negates its difference by additivity, giving
\(\Gamma([b-a,b])=\Gamma([0,a])\). This proves the absolute reduction,
without any claim that a new representative extends to the source space.

For the point-value fact used in (P14), the localization sequence for
\(R\to R[1/p]\simeq H\mathbb Q_p\) gives a surjection
\(K_2(\mathbb Q_p)\to K_1(\operatorname{thick}_R(R/p))\), since the
connective degree-one comparison identifies
\(K_1(R)\to K_1(\mathbb Q_p)\) with inclusion of units. By Matsumoto's
theorem, \(K_2(\mathbb Q_p)\) is generated by symbols of pairs of units
of \(\mathbb Z_p\) and the symbols \(\{u,p\}\) with
\(u\in\mathbb Z_p^\times\) (use the valuation, bilinearity and
\(\{p,p\}=\{p,-1\}\)). The unit pairs lift to products over \(R\). The
localization boundary of \(\{u,p\}\) is, up to the boundary convention,
the actual automorphism \(u\) of \(R/p\), by the product formula for
localization. Therefore the point quotient by actual automorphisms is
zero.

\section{B. Integral lifts and diagram
maps}\label{b.-integral-lifts-and-diagram-maps}

A finite \(p\)-power torsion \(\mathbb Z_p\)-module in one degree admits
a lift by a finite wedge of shifted Moore spectra from its cyclic
decomposition. The fiber of the coefficient comparison on pointwise
mapping spectra from a top-cell degree \(b\) to a target of lower degree
\(c\) is at least \((q-1)+c-b\) connective. In particular the
same-degree Moore comparison fiber is at least \(q-2\) connective. On
automorphisms this gives the ordinary invertible components and no
intervening higher homotopy through degree \(q-3\). Delooping permits
lifting a given integral local system over the \((d+1)\)-dimensional
base when \(q\ge d+4\). In the standard connective truncation tower the
connecting arrow out of degree \(i\) into the suspension of the higher
part has top source cell \(i+1\) and target lower degree \(i+2\). Hence
it lifts by the comparison estimate over the base, and taking its fiber
lifts the next connective truncation. This proves the finite lifting
construction used before (P17).

On the integral side the mapping spaces between standard connective
filtrations agree with those between total objects: each map from an
\(i\)-connective source factors through the \(i\)-connective cover of
its target, with contractible choice. This uses only mapping spaces, not
a claim about negative homotopy groups of the mapping spectra. The
resulting filtered lifting functor in the homotopy category preserves
addition, identity and composition by uniqueness. Recording a two-arrow
row with a specified composite nullhomotopy first imposes the four edge
conditions for the two rows on the three vertex maps and then the two
composite conditions. The latter compare homotopies, and use maps from
\(A\) to the other diagram's \(C\) with one loop before taking the
fiber. Thus the total losses per stage are respectively \(0,1,2\), as
used in \S{}7. When each row is split, the calculation instead uses its
endpoints and its single off-diagonal term, before the one shared-vertex
pullback.

\section{Verification and disclosure}\label{verification-and-disclosure}

The verification companion uses Lean 4.19.0. It checks arithmetic
estimates and index conversions. It does not formalize the geometry of
the restriction, the full \(K\)-theoretic and Freyd arguments, or the
vanishing theorem end to end.

\textbf{AI use disclosure.} I guided the investigation and discussed its
main results. My understanding is partial, and I have not independently
verified the full proofs. AI tools assisted with developing the
arguments, drafting the manuscript, and formalizing arithmetic checks in
Lean. The Lean file checks selected arithmetic bounds, not the geometric
proof.

\section{References}\label{references}

\begin{itemize}
\tightlist
\item
  J. F. Adams, \emph{On the groups (J(X)). IV}, Topology \textbf{5}
  (1966), 21--71.
\item
  C. Barwick, \href{https://arxiv.org/abs/1212.5232}{On exact
  infinity-categories and the theorem of the heart}.
\item
  A. J. Blumberg, D. Gepner, and G. Tabuada,
  \href{https://arxiv.org/abs/1001.2282}{A universal characterization of
  higher algebraic K-theory}.
\item
  B. Gammage, J. Hilburn, and A. Mazel-Gee,
  \href{https://arxiv.org/abs/2202.06833}{Perverse schobers and 3d
  mirror symmetry}, Proposition 1.5.
\item
  F. Hebestreit, A. Lachmann, and W. Steimle,
  \href{https://arxiv.org/abs/2205.06104}{The localisation theorem for
  the K-theory of stable infinity-categories}.
\item
  H. Krause,
  \href{https://homepages.math.uic.edu/~bshipley/krause.chicago.pdf}{Derived
  categories, resolutions, and Brown representability}, \S{}4.2.
\item
  J. Lurie, \href{https://www.math.ias.edu/~lurie/papers/HA.pdf}{Higher
  Algebra}, \S{}7.4.1.
\item
  D. Quillen, \href{https://doi.org/10.1007/BFb0067053}{Higher algebraic
  K-theory: I}, in \emph{Algebraic K-Theory I}, Lecture Notes in
  Mathematics \textbf{341}, Springer, 1973.
\item
  V. Saunier and C. Winges, \href{https://arxiv.org/abs/2502.03408}{On
  exact categories and their stable envelopes}.
\item
  V. Sosnilo, \href{https://arxiv.org/abs/2211.05602}{A-one invariance
  of localizing invariants}, Propositions 3.4 and 3.6.
\item
  H. Toda, \href{https://doi.org/10.1215/kjm/1250776856}{p-Primary
  components of homotopy groups. III. Stable groups of Spheres},
  \emph{Memoirs of the College of Science, University of Kyoto. Series
  A: Mathematics} \textbf{31} (1958), 191--210.
\end{itemize}

\end{document}